\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,top=2.2cm,bottom=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,enumitem,booktabs}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz,float}
\usepackage[hidelinks]{hyperref}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=2em}

\makeatletter\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.6ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}\@secpenalty=0 \makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}\newcommand{\hd}{\hat d}
\definecolor{cB}{HTML}{1F5FA8}\definecolor{cBl}{HTML}{CFE1F5}\definecolor{cO}{HTML}{B85C00}\definecolor{cOl}{HTML}{FBE3C8}\definecolor{cGr}{HTML}{DDDDDD}
\tikzset{num/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=13pt,font=\footnotesize},
  pay/.style={num,fill=cBl,draw=cB,thick}, hub/.style={num,fill=cGr}, sdot/.style={circle,fill=black!45,inner sep=0pt,minimum size=4pt},
  dot/.style={circle,draw=cB,thick,fill=cBl,inner sep=0pt,minimum size=9pt}, odot/.style={dot,draw=cO,fill=cOl}, lab/.style={font=\footnotesize}}
\title{\vspace{-2.5em}Towards optimal distance labels in graphs}
\author{Noy Rotbart\\[1pt] {\small Churney, Copenhagen. \texttt{noy@churney.io}}}
\date{}
\begin{document}
\maketitle
\vspace{-2.2em}
\begin{abstract}
\noindent Since 2016, the best lower and upper bounds for distance labels in graphs with $n$ vertices were $\frac12n$ and $0.793n$ bits, and $\frac14n$ and $\frac12n$ bits for bipartite graphs. We show that $0.6n$ and $\frac13n+o(n)$ bits are enough. Both lower bounds are tight up to $o(n)$ for all graphs without large sparse sets. If we allow an error of one, then $\frac13n+o(n)$ bits are enough for all graphs.

We also show that to find a distance, it is enough to know $o(n)$ distances from each of the two vertices, and the edges in between. This generalizes a proof of Kosowski, Uzna\'nski and Viennot for sparse graphs.
\end{abstract}

\section{Introduction}

A \emph{distance labeling scheme} gives each vertex $x$ of a graph a bit string, its \emph{label}, such that the labels of $x$ and $v$ tell us their distance $d(x,v)$. Here, graphs are connected and unweighted, they have $n$ vertices, and $\log$ has base~$2$. The problem goes back to Graham and Pollak~\cite{GP}. Labels tell us which vertices are adjacent, so by counting graphs, we need about $\frac12n$ bits, and about $\frac14n$ bits for bipartite graphs~\cite{Moon,AGHP}. Since 2016, the best labels have $\frac{\log3}2n+o(n)$ bits, and $\frac12n+o(n)$ bits for bipartite graphs~\cite{AGHP}. What makes the problem hard?

\paragraph{Only one edge is hard.} Between any two vertices, there is a shortest path that we know except for one edge. Kosowski, Uzna\'nski and Viennot~\cite{KUV} show a similar result for sparse graphs, and we generalize their proof.

\begin{theorem}[One edge]\label{one}
In every graph with $n$ vertices, each vertex $x$ has a list $E_x$ of $o(n)$ vertices such that for all $x\ne v$, the distance $d(x,v)$ is the minimum of $d(x,e)+1+d(a,v)$ over all edges $ea$ with $e\in E_x$ and $a\in E_v$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=1cm]
 \foreach \i in {1,4,5}{\node[sdot] (p\i) at (\i,0) {};} \node[num] (p0) at (0,0) {$x$}; \node[num] (p6) at (6,0) {$v$};
 \node[num,draw=cB,thick,fill=cBl] (p2) at (2,0) {$e$}; \node[num,draw=cO,thick,fill=cOl] (p3) at (3,0) {$a$};
 \foreach \i/\j in {0/1,1/2,3/4,4/5,5/6}{\draw[black!60] (p\i)--(p\j);}
 \draw[very thick,dashed] (p2)--(p3) node[midway,above,lab] {?};
 \node[lab,cB] at (1.1,.5) {$d(x,e)$ is in the label of $x$}; \node[lab,cO] at (4.6,.5) {$d(a,v)$ is in the label of $v$};
\end{tikzpicture}
\caption{A shortest path from $x$ to $v$. Here $e$ is on the list of $x$, and $a$ is on the list of $v$.}
\label{fig:one}
\end{figure}

Large distances are easy by Theorem~\ref{known}\ref{long}. So the label of $x$ has room for its list and the distances $d(x,e)$, and only the edge $ea$ is missing (Figure~\ref{fig:one}). Adjacency labels do not help: they tell us if $x$ and $v$ are adjacent, but not if $e$ and $a$ are.

\paragraph{An error of one.} If we allow an error of two, then $o(n)$ bits are enough~\cite{GKU}. For an error of one, the best labels so far have about $\frac12n$ bits~\cite{AGHP}, as many as for adjacency. We need fewer:

\begin{theorem}[Error one]\label{one-off}
All graphs have labels of $\frac13n+o(n)$ bits that tell us a number $u$ with $d(x,v)\le u\le d(x,v)+1$.
\end{theorem}

In a bipartite graph, we also know if $d(x,v)$ is even, so we can correct the error:

\begin{corollary}\label{bip}
Bipartite graphs have distance labels of $\frac13n+o(n)$ bits.
\end{corollary}

In both cases, the lower bound is about $\frac14n$ bits~\cite{AGHP}. The right constant is not $\frac13$: for bipartite graphs, we can also get $0.3255n$ bits, but we leave out the proof, since it is more complicated.

\paragraph{Only sparse sets are hard.} Let $0\le\sigma\le1$. A family of graphs has \emph{no sparse sets above $\sigma$} if all sets of clearly more than $\sigma n$ vertices contain many edges: for each $\delta>0$ there is an $\eta>0$ such that for large $n$, all sets of $(\sigma+\delta)n$ vertices contain at least $\eta n^2$ edges.

\begin{theorem}\label{sparse-sets}
Graphs with no sparse sets above $\sigma$ have distance labels of $\frac12(1+(\log3-1)\sigma)n+o(n)$ bits. With an error of one, $\frac\sigma2n+o(n)$ bits are enough.
\end{theorem}

For $\sigma=1$, these are the old bounds. For $\sigma=0$, and for $\sigma=\frac12$ in the bipartite case, we get:

\begin{corollary}\label{tight}
Graphs with no sparse sets above $0$ have distance labels of $\frac12n+o(n)$ bits. Bipartite graphs with no sparse sets above $\frac12$ have distance labels of $\frac14n+o(n)$ bits.
\end{corollary}

\textbf{So both lower bounds are tight for these graphs.} Almost all graphs are of this kind, but they are easy: they have diameter two. For a larger lower bound, we need large sparse sets.

\paragraph{All graphs.} With large sparse sets, we can still improve the old bound.

\begin{theorem}\label{all}
All graphs with $n$ vertices have distance labels of $0.6n$ bits, if $n$ is large.
\end{theorem}

\begin{table}[H]
\centering\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lccc@{}}
\toprule
Graphs & lower bound & before \cite{AGHP} & now\\
\midrule
all graphs & $0.5n$ & $0.793n$ & $0.6n$\\
all graphs, no sparse sets above $0$ & $0.5n$ & $0.793n$ & $0.5n$\\
bipartite, or error one & $0.25n$ & $0.5n$ & $\frac13n$\\
bipartite, or error one, no sparse sets above $\frac12$ & $0.25n$ & $0.5n$ & $0.25n$\\
\bottomrule
\end{tabular}
\caption{The length of the longest label, up to $o(n)$.}
\label{tab}
\end{table}

\paragraph{The idea for shorter labels.} The distances from $x$ to two neighbours $a$ and $b$ differ by at most $1$, so we should not have to pay for both. In a bipartite graph, look at the distances from $x$ to a few neighbours of $a$ (Figure~\ref{fig:rep}). If two of them are different, say $3$ and $5$, then $d(x,a)$ is $4$, and we only pay for $b$. If all of them are $4$, then we guess that $d(x,b)$ is also $4$, since $b$ is just another neighbour of $a$, and we only pay for~$a$. If there are many disjoint edges $ab$, this saves many bits. If not, then a small set of vertices meets all edges, and we only pay for this set.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \foreach \p/\v in {-1.5/3,-.75/5,0/3}{\draw[black!50] (0,0)--(\p,1.25); \node[hub] at (\p,1.25) {\v};}
 \draw[thick] (0,0)--(1.4,1.25); \node[num] at (0,0) {4}; \node[pay] at (1.4,1.25) {?};
 \node[lab] at (.45,-.05) {$a$}; \node[lab] at (1.85,1.25) {$b$};
 \node[lab] at (0,-.75) {we know $a$, and pay for $b$};
\end{scope}
\begin{scope}[xshift=7cm]
 \foreach \p in {-1.5,-.75,0}{\draw[black!50] (0,0)--(\p,1.25); \node[hub] at (\p,1.25) {4};}
 \draw[thick] (0,0)--(1.4,1.25); \node[pay] at (0,0) {?}; \node[num] at (1.4,1.25) {4};
 \node[lab] at (.45,-.05) {$a$}; \node[lab] at (1.85,1.25) {$b$};
 \node[lab] at (0,-.75) {we guess $b$, and pay for $a$};
\end{scope}
\end{tikzpicture}
\caption{Distances from $x$. The grey ones are in the label of $x$, and we pay only for the blue one.}
\label{fig:rep}
\end{figure}

\section{What we use}\label{sec:tools}

\paragraph{Few.} We fix a small $\eps>0$, let $r=\lceil\eps^{-2}\rceil$, and let $n$ be large. We say that \emph{few} vertices or bits are at most $\gamma n$, and few pairs are at most $\gamma n^2$, where $\gamma$ depends only on $\eps$ and tends to $0$ with~$\eps$. \emph{Few bits do not matter}: in the end, $\eps$ tends to $0$ slowly, and they are $o(n)$. A list of few vertices needs only few bits, if we store it as a subset of all vertices. We only count bits, not time.

\begin{theorem}[Alstrup et al.~\cite{ADKP}, Gawrychowski et al.~\cite{GKU}]\label{known}
The following distance labels exist.
\begin{enumerate}[label=(\alph*)]
\item\label{long} For each $D$, labels of $O(\frac nD\log^2D)$ bits that tell us $d(x,v)$ whenever $d(x,v)\ge D$.
\item\label{estimate} Labels of $o(n)$ bits that tell us a number $\hd(x,v)$ with $d(x,v)\le\hd(x,v)\le d(x,v)+2$.
\end{enumerate}
\end{theorem}

We add both to all labels, with $D=r-2$. If $\hd(x,v)\ge r$, then \ref{long} tells us $d(x,v)$. \emph{So from now on, we only have to find distances less than $r$.} By~\ref{estimate}, there are three options for $d(x,v)$, so a pair $xv$ costs $L=\log3$ bits. If one vertex of each pair stores it, we get the old bound $\frac12Ln$.

\paragraph{Hubs.} In each proof, we choose few vertices, the \emph{hubs}, and all labels contain the distances to them, up to $r+2$. If a shortest path from $x$ to $v$ contains a hub, then $d(x,v)$ is the smallest $d(x,h)+d(h,v)$. So we only have to look at pairs whose shortest paths contain no hub.

Hubs also help if something is wrong for few pairs. \emph{Then only few vertices are in many wrong pairs. We make them hubs, and all others store the right distances for their few wrong pairs.}

\paragraph{Storing answers.} Often, $x$ has to store an answer for each vertex of a set $Y$, but has no room for $Y$. This \emph{retrieval problem} is solved in~\cite{DP} with linear equations modulo $2$, or $3$ for three options.

\begin{theorem}[Dietzfelbinger and Pagh~\cite{DP}]\label{string}
Let $O_a$ be a set of two or three options for each vertex $a$ in a set $Y$. We can store which option is right with $\sum_{a\in Y}\log|O_a|+o(n)$ bits, such that we find the answer for $a\in Y$ if we know $a$ and $O_a$, but not $Y$.
\end{theorem}

\section{Only one edge is hard}\label{sec:one}

We generalize the proof of Kosowski et al.~\cite{KUV} for sparse graphs, with a famous lemma.

\begin{lemma}[Triangle removal, Ruzsa and Szemer\'edi~\cite{RS,Zhao}]\label{removal}
From every graph with $n$ vertices and $o(n^3)$ triangles, we can delete $o(n^2)$ edges such that no triangle is left.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{one}]
The minimum is never less than $d(x,v)$. So for all $x\ne v$, we need one edge $ea$ on a shortest path from $x$ to $v$ with $e\in E_x$ and $a\in E_v$.

We make each vertex a hub with probability $\eps$. A pair $xv$ is \emph{open} if no shortest path from $x$ to $v$ contains a hub. We will mark few pairs such that the following is true. \emph{For each vertex $a\ne x,v$ on a shortest path of an open pair $xv$, one of the pairs $xa$, $av$, $xv$ is marked.}

If there are $m$ vertices on the shortest paths from $x$ to $v$, then $xv$ is open with probability $(1-\eps)^m$. We mark all open pairs with $d(x,v)\ge r$. As $m\ge r$, these are few. For all others, let $i+j<r$, and look at the following graph. It has three copies of each vertex, one for $x$, one for $a$ and one for $v$. Its edges are the pairs $xa$ with $d(x,a)=i$, the pairs $av$ with $d(a,v)=j$, and the open pairs $xv$ with $d(x,v)=i+j$. So in each triangle, $a$ is on a shortest path from $x$ to $v$. We expect only $m(1-\eps)^m\le\frac1\eps$ triangles for each pair $xv$, and these are $o(n^3)$ in total. We mark the $o(n^2)$ edges that we delete with Lemma~\ref{removal}.

We make the few vertices with many marked pairs hubs. For each $x$ that is not a hub, let $B_x$ contain $x$, all hubs, and all $a$ for which $xa$ is marked. If $x$ is a hub, let $B_x$ be the set of all hubs. The list $E_x$ contains $B_x$ and, for each $z\ne x$ in $B_x$, the next vertex from $z$ to $x$ on a shortest path. These are few vertices, so $o(n)$ in the end.

First suppose that a shortest path from $x$ to $v$ contains a vertex $z$ that is in both $B_x$ and $B_v$. By symmetry, let $z\ne v$. The next vertex $a$ from $z$ to $v$ is on the list of $v$, so we take the edge $za$.

Otherwise, $xv$ is open, since hubs are in both sets, and $xv$ is not marked, since then $v$ is in both sets. So each vertex of a shortest path from $x$ to $v$ is in $B_x$ or in $B_v$, but not in both. Let $a$ be the first one in $B_v$. The vertex $e$ before it is in $B_x$, and we take the edge $ea$.
\end{proof}

\section{A few neighbours represent all}\label{sec:rep}

For each $x$, the distances from $x$ to the neighbours of a vertex $a$ take at most three values, since they differ from $d(x,a)$ by at most~$1$. So a small set $P_a$ of neighbours should show us all these values. Let $P_a(x)$ be the set of all $d(x,p)$ with $p\in P_a$.

Sometimes, this fails: an edge $ab$ is an \emph{exception} for $x$ if $d(x,b)\notin P_a(x)$ or $d(x,a)\notin P_b(x)$. Let $\tau=\eps^3$. If an edge without hubs is an exception for at most $2\tau n$ vertices $x$, it is \emph{good}, else \emph{bad}.

\begin{lemma}\label{rep}
We can add few hubs, and choose a set $P_a$ of at most $3/\tau$ hubs among the neighbours of each vertex $a$, such that each vertex has at most $\log^5n$ bad edges.
\end{lemma}
\begin{proof}
For a set $P$ of neighbours of $a$, we say that a neighbour $b$ of $a$ is \emph{new} for $P$ if $d(x,b)\notin P(x)$ for more than $\tau n$ vertices~$x$. We make each vertex a hub with probability $\frac1{\log n}$. If at least $\log^3n$ neighbours are new for $P$, then one of them is a hub, except with probability at most $e^{-\log^2n}$. There are $n^{O(1)}$ choices for $a$ and $P$ with $|P|\le3/\tau$, so with high probability, this is always true.

We start with $P_a=\emptyset$, and add hubs that are new for $P_a$ as long as there are any. Each time, $P_a(x)$ becomes larger for more than $\tau n$ vertices $x$. As $P_a(x)$ has at most three elements, this ends after at most $3/\tau$ steps. Then fewer than $\log^3n$ neighbours of $a$ are new for $P_a$.

If $b$ is not new for $P_a$, and $a$ is not new for $P_b$, then $ab$ is good. So there are at most $n\log^3n$ bad edges. We make the $o(n)$ vertices with more than $\log^5n$ bad edges hubs.
\end{proof}

\paragraph{Options.} If a good edge $ab$ is not an exception for $x$, then $P_a(x)$ gives us these options:
\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lll@{}}
\toprule
$P_a(x)$ & options for $d(x,a)$ & options for $d(x,b)$\\
\midrule
$\{g\}$ & $g-1,\ g,\ g+1$ & $g$\\
$\{g,g+1\}$ & $g,\ g+1$ & $g,\ g+1$\\
contains $g-1$ and $g+1$ & $g$ & $g-1,\ g,\ g+1$\\
\bottomrule
\end{tabular}
\end{center}
We say that one, two and three options have \emph{weight} $0$, $\frac12$ and $1$. \emph{In each line, the two weights add up to $1$.} So the less $P_a(x)$ tells us about $a$, the more it tells us about~$b$.

For $d(x,a)$, we can use $P_a$, but also $P_b$ for each neighbour $b$ of $a$. There is no room for all of them, but a few are enough, the \emph{helpers} of $a$. The label of $a$ contains $P_a$ and the sets $P_b$ of all helpers $b$. Among all options that they give for $d(x,a)$, we take those with the smallest weight $w_x(a)$. If $P_a$ is empty, we take the three options from Theorem~\ref{known}.

\begin{lemma}\label{help}
We can choose at most $\frac2\eps$ helpers for each vertex, such that for each good edge $ab$, we have $w_x(a)+w_x(b)\le1$ for all but $\eps n$ vertices $x$.
\end{lemma}
\begin{proof}
We start without helpers. As long as $a$ has a good edge $ab$ such that $P_b$ gives options for $a$ with a weight smaller than $w_x(a)$ for more than $\eps n$ vertices~$x$, we make $b$ a helper of $a$. Each time, $w_x(a)$ becomes smaller by at least $\frac12$ for more than $\eps n$ vertices $x$, so this happens at most $\frac2\eps$ times. In the end, for all but $\eps n$ vertices~$x$, the weights $w_x(a)$ and $w_x(b)$ are at most those from $P_b(x)$, which add up to $1$.
\end{proof}

The options for $d(x,a)$ are only wrong if the edge from $a$ to a helper is an exception for~$x$. For each $a$, these are at most $\frac2\eps\cdot2\eps^3n$ vertices $x$. So few pairs are wrong, and we correct them.

\section{An error of one}\label{sec:error}

We prove Theorem~\ref{one-off}. For two options $g$ and $g+1$, we take $u=g+1$, and need no bit. For three options $g-1$, $g$ and $g+1$, one bit is enough, since $u=g$ or $u=g+1$ is right. \emph{So $x$ only pays for $a$ if $w_x(a)=1$.} Let $Z_x$ be the set of these vertices $a$, without hubs. By Lemma~\ref{help}, it almost never contains both ends of a good edge, so it cannot be large. The following theorem tells us how large.

\begin{theorem}[Balinski~\cite{Bal}, Nemhauser and Trotter~\cite{NT}]\label{half}
The vertices of each graph can be divided into three sets $I$, $K$ and $C$ such that all neighbours of $I$ are in $K$, there is a matching of $K$ into $I$, and $C$ is divided into edges and cycles.
\end{theorem}

For bipartite graphs, $C$ can be empty, and this is K\H{o}nig's theorem. We apply Theorem~\ref{half} to the graph of good edges. Let $K$ have $kn$ vertices, let $C$ have $cn$, and let the matching miss $jn=(1-2k-c)n$ vertices of $I$.

For each $x$, we add up the weights $w_x(a)$. On the matching edges, the sum is at most $kn$, and on the edges and cycles of $C$, it is at most $\frac12cn$. By Lemma~\ref{help}, this is only wrong for few edges, if we make few vertices $x$ hubs. Let $\mu=k+\frac12c$. So up to few vertices, $Z_x$ has at most $(\mu+j)n=(1-\mu)n$ vertices, and at most $\frac12cn$ in $C$. \emph{We find labels of $\frac12(1-\mu)n$ and of $\mu n$ bits. One of these is at most $\frac13n$.}

\paragraph{Labels of $\frac12(1-\mu)n$ bits.} We put all vertices on a circle in random order. The label of $x$ contains one bit for each $a\in Z_x$ on the half of the circle that follows~$x$. With high probability, this is about half of $Z_x$ for all $x$. So we need $\frac12(1-\mu)n$ bits, by Theorem~\ref{string}. We can assume that $v$ is on the half that follows $x$. Its label gives us the options. So we know if $v\in Z_x$, and find~$u$.

\paragraph{Labels of $\mu n$ bits.} The label of $x$ contains one bit for each $a\in Z_x$ in $C$, and one bit for each $z\in K$. This is enough: as $z$ is in a good edge, $P_z$ contains a hub $q(z)$, and $d(x,z)-d(x,q(z))$ is $-1$, $0$ or $1$. To read this bit, we have to know $q(z)$, but nobody has room for a list of all $q(z)$. So we sort $K$ by $q(z)$, and all labels contain the number of vertices $z$ with $q(z)=h$, for each hub $h$.

Now let $P$ be a shortest path from $x$ to $v$. \emph{First suppose that $P$ does not meet $K$.} The label of $v$ lists all vertices $w$ that $v$ can reach by $\ell(w)<r$ steps along bad edges. These are at most $(\log^5n)^r$, so there is room for $\ell(w)$, for $P_w$ and the sets of its helpers, and for one bit that tells us if $w$ is in $C$. As good edges from $I$ lead to $K$, all edges of $P$ from $v$ to its first vertex $w$ in $C$ are bad. So we know $\ell(w)$, and $d(x,w)$ up to an error of one. Without such a $w$, $x$ is on the list.

\emph{Now suppose that $P$ contains a vertex $z\in K$.} If we add two distances to $z$, then the error can be two. But by Theorem~\ref{one}, we know one of them exactly. We add the list $B_x$ from its proof to the label of $x$, with the distances. We also add a second list, with the places of all $z\in B_x$ in the sorted order of $K$, and again the distances. If a vertex of $P$ is in both $B_x$ and $B_v$, then we find $d(x,v)$. Otherwise, each vertex of $P$ is in one of them. So $z$ is in $B_v$, say, and we know $d(v,z)$, and $d(x,z)$ up to an error of one. In all cases, we take the minimum of all sums that we know.\qed

\section{Only sparse sets are hard}\label{sec:sparse}

We prove Theorem~\ref{sparse-sets}. By Lemma~\ref{help}, each good edge is in at most $\eps n$ sets $Z_x$. So $Z_x$ contains more than $\sqrt\eps n^2$ good edges only for few vertices $x$, and we make them hubs. There are only $O(n\log^5n)$ bad edges. So $Z_x$ is sparse, and has at most $\sigma n$ vertices, up to few.

With an error of one, the first label of Section~\ref{sec:error} needs one bit for half of $Z_x$, so $\frac\sigma2n$ bits are enough. Without an error, $x$ needs $L$ bits for each vertex in $Z_x$, and at most one bit for all others. For half of the circle, these are $\frac12(1+(L-1)\sigma)n$ bits.\qed

\section{All graphs}\label{sec:all}

We prove Theorem~\ref{all} with two labels.

\paragraph{The first label.} Each $x$ stores its distances for half of the circle, as above. One, two and three options of weight $w$ need $0$, $1$ and $L$ bits, so at most $2w$ bits. By the sums of weights in Section~\ref{sec:error}, these are at most $\frac12(2k+c+Lj)n$ bits.

\paragraph{The second label.} All labels contain the distances to $K$ and $C$. For $K$, sorted as before, this needs $Lkn$ bits, and for $C$, it needs $cn$ bits. We find $d(x,v)$ as with the second label in Section~\ref{sec:error}. This is even easier now, since both distances to $z\in K$ are exact. As $2k+c+j=1$, the better one of the two labels has at most $\frac L{L+1}n<0.614n$ bits.

\paragraph{A better second label.} Each pair in $C$ is stored twice. To get below $0.6n$, we share this work:
\begin{itemize}
\item \emph{Pairs with $K$} are stored as before.
\item \emph{Pairs in $C$} are stored once, as in the first label.
\item \emph{Pairs between $I$ and $C$} are also stored once. We put the vertices of $I$ and $C$ at random points of a circle. A vertex $v\in I$ stores all vertices of $C$, except those on the eighth of the circle after $v$. These store $v$ instead.
\item \emph{Pairs in $I$} are not stored, except for a few that we choose below.
\end{itemize}
Let $P$ be a shortest path between $x$ and $v$ in $I$. If $P$ meets $K$, then $d(x,v)$ is the smallest $d(x,z)+d(z,v)$ with $z\in K$. If not, we use the lists from Section~\ref{sec:error}, now also with places on the circle. Then $x$ is on the list of $v$, or $P$ looks like this:
\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1cm]
 \node[num] (x) at (0,0) {$x$}; \node[num] (v) at (6,0) {$v$};
 \node[num,draw=cB,thick,fill=cBl] (a) at (2,0) {$y$}; \node[num,draw=cO,thick,fill=cOl] (b) at (4,0) {$w$};
 \draw[black!60] (x)--(a) node[midway,above,lab,black] {bad edges}; \draw[black!60] (b)--(v) node[midway,above,lab,black] {bad edges}; \draw[thick,dashed] (a)--(b);
 \node[lab,cB] at (2,-.45) {on the list of $x$}; \node[lab,cO] at (4,-.45) {on the list of $v$};
\end{tikzpicture}
\end{center}
Here $y$ and $w$ are the first vertices of $C$ from both sides. \emph{We find $d(x,v)$ if $x$ stores $w$, or if $v$ stores $y$.} So we take the minimum of $\hd(x,v)$ and all $d(x,w)+\ell(w)$ and $d(v,y)+\ell(y)$ that we know. This is only wrong if $w$ is on the eighth after~$x$, \emph{and} $y$ on the eighth after~$v$, so with probability $\frac1{64}$.

So each $x\in I$ also stores a list of all $v$ for which this is wrong, and the right distance. We number the vertices of $I$ on another circle, so $x$ only needs the $v$ in the half that follows it. These are $m=\frac12(k+j)n$ vertices. With high probability, about $\frac m{64}$ of them are on the list, for all~$x$. To see this, we fix the places of $x$ and of all vertices on its list. For all but $(\log^5n)^{2r}$ vertices $v$, the probability is still $\frac1{64}$. Each other vertex changes at most $(\log^5n)^r$ entries, so we can use McDiarmid's inequality for the sum.

The list needs $H(\frac1{64})m$ bits for the choice of the vertices, where $H$ is the entropy, and one bit for each of them, since at most two options are smaller. These are less than $0.066(k+j)n$ bits.

\paragraph{Counting.} The table shows how many bits we need for each matching edge, each vertex of $C$, and each vertex of $I$ outside the matching. A vertex in $K$ only needs its $Lkn$ bits. A vertex $x\in C$ only uses its distances to $K$ for pairs with $K$, and there, we know the options. As $x$ only stores an eighth of $I$, and the weights add up to $1$, the two ends of a matching edge need at most $\max\{L,1+\frac18,\frac18L\}=L$ bits on average.
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lccc@{}}
\toprule
& $k$ & $c$ & $j$\\
\midrule
first label & $1$ & $0.5$ & $0.793$\\
second label, vertex of $C$ & $1.585$ & $0.5$ & $0.199$\\
second label, vertex of $I$ & $1.651$ & $0.875$ & $0.066$\\
\midrule
$0.6n=0.6(2k+c+j)n$ & $1.2$ & $0.6$ & $0.6$\\
\bottomrule
\end{tabular}
\end{center}
In each column, the last line is larger than $\frac23$ of the first line plus $\frac13$ of the second, and larger than $0.734$ of the first plus $0.266$ of the third. So the better label has less than $0.6n$ bits.\qed

\bigskip\noindent\textbf{Use of AI.} We used Claude and Gemini to write this paper. The author checked all proofs.

\end{document}